\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.04in,top=.93in,bottom=.96in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The Exponential Cost of Strong Multiplication in Secret Sharing},pdfauthor={Guy Zyskind}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\F}{\mathbb F}
\newcommand{\calH}{\mathcal H}
\newcommand{\calA}{\mathcal A}
\newcommand{\one}{\mathbf1}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\wt}{\operatorname{wt}}

\newcommand{\ind}[1]{\one_{\{#1\}}}
\title{\bfseries\fontsize{17}{20}\selectfont The Exponential Cost of Strong Multiplication\\in Secret Sharing}
\author{Guy Zyskind\\[-1pt]\normalsize University of Miami\\[-1pt]
\normalsize\href{mailto:guyzyskind@miami.edu}{\texttt{guyzyskind@miami.edu}}}
\date{}
\begin{document}
\pagenumbering{roman}
\maketitle
\thispagestyle{plain}
\begin{abstract}
Can every linear secret-sharing scheme for a $Q_3$ access structure
be made strongly multiplicative with a polynomial increase in size?
We give a negative answer to this question of Cramer. We construct
explicit access structures on $n$ players with linear-size monotone
formulas for which the minimum total share length for strong
multiplication is $2^{\Theta(n)}$ over every finite field.

The lower bound holds per secret element even when the dealer is
nonlinear and shares arbitrarily many secrets together. We require
only perfect privacy and exact recovery of the inner product of two
secret vectors by a linear combination of the surviving players'
local share products after each allowed erasure.

We use privacy for two erasures and multiplication after a third
to obtain a matrix identity. We weight the identity by a function
of the three erasures and sum over the third. A system of inconsistent
equations on a colored graph gives weights for which the resulting
matrix has large rank, while each player's contribution has rank
bounded by its share length times a common factor. The ratio of the
full rank to this factor is exponential.
\end{abstract}
\clearpage
\section*{Statement on AI Use}
\pdfbookmark[1]{Statement on AI Use}{ai-use}
The author directed a study of open problems in secure computation
with OpenAI's Codex. He asked for an independent assessment of the
proposed answer to Cramer's question and a formal proof covering both
the construction and the lower bound.

OpenAI's GPT-6.3 Astra proposed the colored graph construction and a
scalar lower bound using slice rank. Codex developed the matrix
argument for packed secrets, used equality tests on the edges and
extended the proof to nonlinear dealers. Codex wrote the manuscript
and formalized the separation in Lean. Separate Codex sessions checked
the proof and tested finite cases. Anthropic's Claude Fable~5.2
independently reviewed the mathematical argument.

\clearpage
\pagenumbering{arabic}
\section{Introduction}

How much larger must a linear secret-sharing scheme be if it has
to support multiplication after any allowed set of players drops out?
Cramer, Damg{\aa}rd and Maurer~\cite{CDM} showed that ordinary
multiplication costs at most a factor of two whenever no two corrupt
sets cover the players. Strong multiplication is possible precisely
when no three corrupt sets cover the players, the $Q_3$ condition~\cite{HM,CDM}.
Cramer, Damg{\aa}rd and Maurer~\cite[discussion after Theorem~7]{CDM}
left open the cost of the strong form.
In 2002, Cramer~\cite[Section~2.32]{Cramer} asked whether the
minimum size with strong multiplication is polynomial in the
ordinary linear sharing complexity. See also~\cite{Codes,Zhang}.
Replicating one additive share for each maximal corrupt set gives
an upper bound of $n2^n$ field elements. We show that an exponential
cost is sometimes necessary even for a linear-size input scheme.

\begin{theorem}\label{thm:main}
For every square $N=L^2\ge4\cdot10^7$, put
\[
 h=64N,\quad t=\lfloor N/10^7\rfloor,\quad B=2^{160},\quad
 D_0=2(256\cdot 10^7 B^{12}+39).
\]
There is an explicit $Q_3$ access structure on $n$ players, with
$n$ unbounded as $L$ grows, satisfying the following properties.
\begin{enumerate}
\item It has $6B^{4h}=2^{\Theta(n)}$ maximal corrupt sets and a
monotone formula with at most $6B^{64}n$ leaves. Over every finite
field it admits a linear sharing of one element within this size.
\item Let $K$ be a finite field and $\ell\ge1$. Suppose a dealer
shares each $a\in K^\ell$ as a random $U\in\prod_u K^{s_u}$ whose
marginal on every corrupt set of this structure is independent of
$a$. For each such set $A$, suppose there are matrices
$C_u(A)\in K^{s_u\times s_u}$, zero for $u\in A$, satisfying
\[
           a^\top b=\sum_u U_u^\top C_u(A)V_u
\]
for every $a,b$ and every pair $U,V$ in the respective supports.
Then the total share length satisfies
\[
             s=\sum_u s_u\ \ge\ \ell\,2^{38t-122}
                 \ \ge\ \ell\,2^{\lfloor n/D_0\rfloor}.
\]
\end{enumerate}
\end{theorem}

For $\ell=1$ this rules out a polynomial bound in the size of the
input monotone span program, even if the conversion changes fields.
For arbitrary $\ell$, summing the outputs of coordinatewise
multiplication gives the inner product. Thus packing more secrets
cannot reduce the cost per element below exponential. The same
conclusion holds for the average and maximum share lengths divided
by $\ell$, since both are at least $s/(n\ell)$.

\paragraph{Proof idea.}
We encode inconsistent vertex equations in the policy.
A player common to three complements of corrupt sets identifies
a violation. Each complement supplies only part of the input to
the equations. Testing whether a coalition meets every complement
splits into independent tests on short cycles, giving a small
monotone formula.

Privacy localizes differences of shares to the first two complements.
The third determines the recombination coefficients. We weight the
resulting identity and sum over the third input. For each player
we can then group the products by one of their two share indices.
This costs one rank unit per coordinate for each separated term of
the weight. The full matrix contains one copy of a large identity
matrix for each secret coordinate.

\paragraph{Related work.}
Zhang et al.~\cite[Theorems 2 and 3]{Zhang} relate strong
multiplication to multiplication of three secrets. Barkol, Ishai
and Weinreb~\cite{BIW} give general constructions for higher
multiplicity. Eriguchi, Kunihiro and Nuida~\cite{EKN} obtain
polynomial size when players form a constant number of
interchangeable classes. The six labels in our construction index
families of corrupt sets. Players within a family can have different
incidences. Damg{\aa}rd, K{\"o}lker and Miltersen~\cite[Theorem 4]{DKM}
show how to compose strongly multiplicative gates. Our small formula
uses AND gates, whose access structures already fail $Q_2$ at fan-in
two. The $Q_3$ property holds for the whole formula.

Our vertex constraints are Tseitin equations. The use of roots
of unity to study them in a different characteristic is related to
degree lower bounds for polynomial calculus~\cite{BGIP}. Rank
comparisons on rectangles occur in the work of Razborov~\cite{Raz}
and G\'al~\cite{Gal}. Our edge tests are related to lifting arguments
for span-program lower bounds~\cite{PR,Simple}. Here the span program
itself is small. Multiplication supplies a third family of sets.
We sum over this family with two lists of inputs tied together,
producing a large identity matrix after projection.
Each input appears on just two edge colors, which form short cycles.
All three colors together give an expanding graph.

\section{The model and a rank bound}\label{sec:rank}

Let $P$ be a set of $n$ players and let $\calA$ be a downward
closed family of corrupt subsets of $P$. Write $\calH$ for the complements of maximal
corrupt sets. A coalition is qualified if it lies outside $\calA$,
equivalently if it meets every $H\in\calH$. Under $Q_3$, any three
members of $\calH$, with repetitions allowed, intersect.

A dealer shares $a\in K^\ell$ by sampling a vector
$U\in\prod_{u\in P}K^{s_u}$. Write $s=\sum_u s_u$. Qualified sets
recover $a$, and the marginal on any corrupt set is independent of
$a$. We use only this last condition for the lower bound.
For each $A\in\calA$ we require matrices $C_u(A)\in K^{s_u\times s_u}$,
zero for $u\in A$, such that
\begin{equation}\label{eq:recombine}
           a^\top b=\sum_u U_u^\top C_u(A)V_u
\end{equation}
for every pair of secrets and all shares $U,V$ in their supports.
The matrices may depend on $A$ and use all ordered pairs of local
coordinates. They are fixed before the secrets and the dealer's
coins are chosen. For a linear dealer and $\ell=1$ this is the usual
strong multiplication requirement~\cite[Definition 1]{Zhang}.
Interactive multiplication lies outside this model.

For comparison, use replicated sharing~\cite{Maurer}. Split the secret additively into $|\calH|$ pieces,
uniformly subject to their sum, and give piece $H$ to all players
in $H$. Every corrupt set misses a whole piece, and every qualified
set sees them all. If the survivors contain $H''$, every pair of
pieces $H,H'$ has a common surviving holder in $H\cap H'\cap H''$.
Sum the inner products over all ordered pairs, using one such
holder per pair. This gives
$s\le \ell n|\calH|$. Thus $\log_2(s/\ell)=O(n)$ is attainable.
The constant in the linear lower bound of Theorem~\ref{thm:main}
is much smaller than the one in this upper bound.

\subsection{Three families of complements}

Choose any three finite families $H_X(x),H_Y(y),H_Z(z)$ of
complements of allowed erasures. Write
\[
  R_u=\{x:u\in H_X(x)\}\times\{y:u\in H_Y(y)\}
       \times\{z:u\in H_Z(z)\}.
\]
For each $x$ and each standard basis vector $e_i$ choose shares of
$e_i$ and of $0$ agreeing off $H_X(x)$. Equal marginal laws have the
same nonempty support there, so the choice exists. Let $f_u(x,i)$
be the difference at player $u$. Choose $g_u(y,j)$ in the same way
for $H_Y(y)$. Write $C_u(z)=C_u(P\setminus H_Z(z))$. Take the
alternating sum of~\eqref{eq:recombine} for the four possible
pairs of the chosen shares. Bilinearity gives
\begin{equation}\label{eq:id}
 \ind{i=j}=\sum_u f_u(x,i)^\top C_u(z)g_u(y,j).
\end{equation}
Each player's summand vanishes off $R_u$. The differences themselves
need never occur as actual shares.

\begin{lemma}\label{lem:rank}
Let $W$ be a function on the product of the three finite index
sets with values in an extension field of $K$. Put
$M(x,y)=\sum_z W(x,y,z)$. Suppose that for each player $u$ there
are at most $r$ functions on the full product, each of the form
\[
                 F(x)G(y,z) \qquad\text{or}\qquad F(y)G(x,z),
\]
whose sum agrees with $W$ on $R_u$. Then $\ell\,\rank M\le rs$.
\end{lemma}
\begin{proof}
Multiply~\eqref{eq:id} by $W$ and sum over $z$. With row index
$(x,i)$ and column index $(y,j)$ the left side is $M\otimes I_\ell$.
Since the contribution of $u$ vanishes off $R_u$, we may
use its decomposition throughout the sum. A term of the first form
then contributes
\[
 \sum_{a=1}^{s_u}
   \bigl(F(x)f_{ua}(x,i)\bigr)
   \left(\sum_z\sum_{b=1}^{s_u} G(y,z)C_{uab}(z)g_{ub}(y,j)\right).
\]
This is a sum of $s_u$ outer products. For the second form group
by $b$ instead. Subadditivity of matrix rank gives the claim.
\end{proof}

\paragraph{Scope of the argument.}
The lower bound uses only matching supports on corrupt sets and
works over any field with discrete share distributions. It uses
no reconstruction hypothesis. If the target is $a^\top Jb$,
the same proof replaces $I_\ell$ by $J$ and $\ell$ by $\rank J$.
For instance, multiplication in a degree-$\ell$ extension followed
by a nonzero linear functional has rank $\ell$ over the base field,
since multiplication by any nonzero element is bijective.

\section{The access structures}\label{sec:policy}

We need a graph with two competing properties. Any two colors
should decompose into many independent pieces. All three together
should have no small balanced cut.

\begin{lemma}\label{lem:graph}
For every square $N\ge4\cdot10^7$ there is an explicitly
constructible connected cubic bipartite graph with a proper edge
coloring by $XY,XZ,YZ$. Each color has $h=64N$ edges. Every cycle
formed by two colors has length at most $32$. A cut with fewer than
$t=\lfloor N/10^7\rfloor$ edges has a side with fewer than a quarter
of the vertices.
\end{lemma}
We prove the lemma in Section~\ref{sec:graph}. Fix such a graph
$G=(V,E)$, with $t\ge4$. Orient its edges and let $\delta_v$ be
the signed incidence row at $v$, with $+1$ on outgoing edges and
$-1$ on incoming edges. Give one vertex charge
$b_v=1$ and every other vertex charge zero.

\paragraph{Inputs to the equations.}
Fix $B=2^{160}$, $q=B-1$, $\Sigma=(\{\bot\}\cup[q])^2$ and
$D=|\Sigma|=B^2$. Write $E_0(a,b)=1$ if $a=b\ne\bot$ and $0$
otherwise. Use two copies of the following system, one for each
$p\in\{2,3\}$. The groups $X,Y,Z$ each supply one symbol of
$\Sigma$ on every edge whose color contains that group. A group
assignment is a list of $2h$ symbols. For an edge with symbols
$s,r$, in the order of its color, put
\begin{equation}\label{eq:value}
   a_e=E_0(s_1,r_1)-E_0(s_2,r_2)\quad\text{in }\F_p .
\end{equation}
Choosing the symbols gives the values $0,1,-1$, which exhaust $\F_p$. The
vertex equations
\[
                       \delta_v\cdot a=b_v \qquad(v\in V)
\]
are inconsistent, since summing them gives $0=1$.

\paragraph{Players and complements.}
A label is a pair $(p,I)$ with $I\in\{X,Y,Z\}$. For each prime,
vertex and assignment $\sigma$ of the six incident symbols violating
the equation there, create a player $(p,v,\sigma)$. This player
belongs to $H_{p,I}(x)$ exactly when its two group-$I$ symbols
agree with the assignment $x$. It belongs to no set of the other
prime. For each nonempty subset of at most three of the six labels,
except the two triples consisting of all three groups of one prime,
add a player belonging to all sets of the specified labels and no
others. There are $6+15+20-2=39$ such players. Declare the corrupt
sets to be all subsets of complements of the displayed $H$'s.

For three displayed sets, take the subset of their distinct labels. Its
additional player belongs to all three sets unless the
labels form one of the two excluded triples. In that case the
three assignments specify every symbol in one copy. A violation
gives a common player. This proves $Q_3$.

Sets of different labels are incomparable by the players for
singleton labels. For distinct assignments of one label, take an
endpoint of an edge on which they differ. Fix the two incident
symbols of the first assignment there. The edge whose color omits
this group still has both symbols free. Varying its value forces
a violation, giving a player absent from the second set. Interchanging
the assignments proves incomparability in both directions. Hence
there are exactly $6D^{2h}$ maximal corrupt sets. There is at least
one player for each vertex of each copy, and at most $D^6$ per
vertex per copy. Thus
\begin{equation}\label{eq:n}
                  4h\le n\le 4hD^6+39 .
\end{equation}

The separation is asymptotic. Even the smallest instance has
more than $2^{1920}$ players. At the charged vertex of each copy
there are $(B^2-q)^6$ assignments for which all six digit tests
are zero. Each violates the equation, and the two copies together
give at least $2B^{12}(1-6/B)>B^{12}$ players.

\paragraph{A small monotone formula.}
For a fixed label, a coalition containing an additional player of
that label meets all its sets. Otherwise consider the cycles of the
two colors containing the group. For each cycle form the following
test. For every assignment of the group's symbols on that cycle,
the coalition must contain a player of this copy at a vertex of the
cycle agreeing with the assignment. This is an AND of ORs of player
variables. Take the OR of the cycle tests. If any test passes, the
coalition meets every set for the label. If all fail, combine a
failing assignment from each cycle. Their union gives a single
assignment whose set the coalition misses.

For each label take the OR with its additional players, then take
the AND over the six labels. The formula has depth at most four,
with gates AND, OR, AND, OR from the root. A violation player can
occur for three labels. On each corresponding cycle it fixes two
of at most 32 symbols, leaving at most $D^{30}$ assignments. Each
additional player occurs at most three times. This gives at most
$3D^{30}n\le 6B^{64}n$ leaves, with $B^{64}=2^{10240}$.

We use the sharing construction of Benaloh and Leichter~\cite{BL}.
At each AND gate split the incoming field element uniformly into
additive shares for its children. At each OR gate send the same
element to all children. Use fresh independent coins below each
gate. A true subtree reconstructs by induction. At a false OR all
child views are independent of the incoming value and conditionally
independent given it. At a false AND at least one child hides its
piece, and every proper subset of pieces has a distribution
independent of their sum. This proves perfect privacy by induction,
including when a player labels several leaves. The construction is
linear, with one coordinate per leaf, and hence gives a monotone span
program~\cite{KW} of the same size.

\section{A witness for the rank bound}\label{sec:witness}

Fix a sharing field $K$. Choose $p\in\{2,3\}$ different from
$\operatorname{char}K$. Work in a finite extension containing a
primitive $p$th root of unity $\omega$. Exponents are in $\F_p$.
A field of characteristic $p$ has no primitive $p$th root.
The two copies ensure that one works for every $K$.
Order the $h$ edges of each color arbitrarily. Write
$\Gamma=[q]^2\subseteq\Sigma$. Use the entire domains
$x=(x_{XY},x_{XZ})$ and $y=(y_{XY},y_{YZ})$. For the third family
use only assignments
\[
                      (z_{XZ},z_{YZ})=(z,z),\qquad z\in\Gamma^h .
\]
Fix any bijection from the $XZ$ edges to the $YZ$ edges and use
corresponding orders for the two lists. These are legal erasures.
A player of the other copy belongs to none of these sets. Every
additional player misses at least one of the three chosen labels
by construction. Thus $R_u$ is empty for all these players.
For the remaining players a nonempty $R_u$ fixes the six symbols
of a violation. If the repeated list prevents this assignment,
$R_u$ is again empty.

\subsection{Edge factors and coefficients}

For $j\in\F_p$ define the edge factor
\begin{equation}\label{eq:edge}
   T_j(s,r)=\omega^{(1-j)E_0(s_1,r_1)+(1+j)E_0(s_2,r_2)} .
\end{equation}
Two properties of these factors drive the proof. First, increasing
$j$ by $\lambda$ multiplies $T_j$ by $\omega^{-\lambda a_e}$.
Second, if $j\ne0$ then $j=1$ or $-1$, so $T_j$ ignores at least
one digit at each end. For $p=2$ it is constant.

Write $\wt(\alpha)$ for the number of nonzero entries of
$\alpha\in\F_p^E$. For $\wt(\alpha)<t$ define $d(\alpha)=0$ unless
$\alpha$ is a gradient, meaning $\alpha=\sum_v \phi_v\delta_v$ for
some $\phi\in\F_p^V$. For such a gradient choose $\phi$ with most
frequent value zero and put
\[
                         d(\alpha)=\omega^{\sum_v b_v\phi_v}.
\]
This is well defined. Connectivity makes $\phi$ unique up to adding
a constant. A largest value class has at least $|V|/3$ vertices
and boundary at most $\wt(\alpha)<t$. Lemma~\ref{lem:graph} makes
its size greater than $3|V|/4$. Adding $\lambda$ to one vertex
leaves a strict majority unchanged. Consequently, whenever both
weights are below $t$,
\begin{equation}\label{eq:shift}
             d(\alpha+\lambda\delta_v)=\omega^{\lambda b_v}d(\alpha).
\end{equation}
For a nongradient both sides are zero. In particular $d(0)=1$.

Use the edge inputs $s_e,r_e$ specified by $x,y,(z,z)$ and set
\begin{equation}\label{eq:W}
 W(x,y,z)=\sum_{\wt(\alpha)<t}d(\alpha)\prod_{e\in E}T_{\alpha_e}(s_e,r_e),
 \qquad M(x,y)=\sum_{z\in\Gamma^h}W(x,y,z).
\end{equation}

\subsection{Global rank}

\begin{lemma}\label{lem:global}
The matrix $M$ has rank at least $q^{4h}$.
\end{lemma}
\begin{proof}
For $i=(i_1,i_2)\in\Gamma$ take the row functional
\[
  L_i=\frac{(e_{i_1}^\top-e_\bot^\top)\otimes
                (e_{i_2}^\top-e_\bot^\top)}{(\omega-1)^2}
\]
on the first symbol of an edge. For $j\ne0$ one difference kills
$T_j$ because a digit is absent. For $j=0$ the
two differences each extract $(\omega-1)$ times an equality indicator.
Thus
\begin{equation}\label{eq:proj}
                    L_i T_j(\cdot,r)=\ind{j=0}\ind{i=r}.
\end{equation}

Apply these functionals to both lists of $x$ and to the $YZ$ list
of $y$. Restrict the $XY$ list of $y$ to $\Gamma^h$. These are
separate linear maps on the rows and columns of $M$. Each edge
receives exactly one functional, and the other symbol lies in $\Gamma$.
Hence only $\alpha=0$ survives, with coefficient one.
For projected row $(a,c)$ and column $(b,d)$, all four lists in
$\Gamma^h$, the entry is
\[
          \sum_{z\in\Gamma^h}\ind{a=b}\ind{c=z}\ind{d=z}
                 =\ind{(a,c)=(b,d)} .
\]
This is the identity of order $|\Gamma|^{2h}=q^{4h}$. Linear maps
on either side cannot increase rank.
\end{proof}

\subsection{The contribution of one player}

\begin{lemma}\label{lem:local}
On each $R_u$, the function $W$ agrees with a sum of at most
\[
              B^{4h-(t-3)/4}(1+2B^{-1/4})^{3h}
\]
terms of the two forms in Lemma~\ref{lem:rank}.
\end{lemma}
\begin{proof}
Fix a nonempty $R_u$ and let $v$ be its violated vertex. First
consider the indices $\alpha$ with at most $t-4$ nonzero coordinates
outside the three edges incident to $v$. All ways of filling in the
three remaining coordinates have weight below $t$. Adding $\delta_v$
therefore permutes the indices of this partial sum $\Sigma_1$.
By~\eqref{eq:edge} and~\eqref{eq:shift}, on $R_u$ we have
\[
       \Sigma_1=\omega^{b_v-\delta_v\cdot a}\Sigma_1 .
\]
The exponent is nonzero, so $\Sigma_1=0$. Every remaining index
has weight $w\ge t-3$.

The numbers of nonzero edges incident to $X$ and to $Y$ add up
to at least $w$, since an $XY$ edge counts twice and every other
edge counts once. Choose a group incident to at least $w/2$ such
edges. Suppose it is $X$. Its full input has $4h$ digits, and at
least $w/2$ are ignored by the product in~\eqref{eq:W}. For each
possible list of the retained digits take its indicator as a
function of $x$ and multiply by the value of the summand for that
list as a function of $(y,z)$. This uses at most $B^{4h-w/2}$
terms. The same count applies with $Y$ chosen. This choice can be
made independently for every $\alpha$.

There are $\binom{3h}{w}(p-1)^w$ indices of weight $w$. For
$w\ge t-3$ we have $B^{-w/2}\le B^{-(t-3)/4} B^{-w/4}$.
Consequently the count is at most
\[
 B^{4h-(t-3)/4}\sum_{w=0}^{3h}\binom{3h}{w}
                  \bigl((p-1)B^{-1/4}\bigr)^w
 \ \le\ B^{4h-(t-3)/4}(1+2B^{-1/4})^{3h} .
\]
\end{proof}

\subsection{The separation}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Section~\ref{sec:policy} proves the first part, subject to the
graph construction below. Lemmas~\ref{lem:rank}, \ref{lem:global}
and~\ref{lem:local} give
\begin{equation}\label{eq:rate}
 \frac{s}{\ell}\ \ge\
 (1-2^{-160})^{4h}\,2^{40(t-3)}(1+2^{-39})^{-3h}.
\end{equation}
For $0\le x\le1$ and an integer $m$ with $mx\le1/2$,
Bernoulli's inequality gives $(1-x)^m\ge1/2$ and
$(1+x)^{-m}\ge(1-x)^m$. Since $N<10^7(t+1)$,
\[
  4h\le 2^{159}(t+1),\qquad 3h\le 2^{38}(t+1).
\]
Each of the two loss factors in~\eqref{eq:rate} is therefore at
least $2^{-(t+1)}$, by grouping the factors into $t+1$ blocks
of sizes at most $2^{159}$ and $2^{38}$, respectively. We obtain $s/\ell\ge 2^{38t-122}\ge 2^t$
for $t\ge4$. By~\eqref{eq:n},
\[
    n\le (256\cdot10^7 B^{12}+39)(t+1),\qquad
    n/D_0\le(t+1)/2\le t .
\]
This gives the second claimed inequality.
\end{proof}

\begin{corollary}\label{cor:triple}
The same lower bound holds for a perfectly private sharing that
admits a sum of local trilinear forms computing
$\sum_{i=1}^\ell a_i b_i c_i$ with all players present.
\end{corollary}
\begin{proof}
For each erasure choose shares of the all-ones vector and of zero
that agree on the erased players. Substitute their difference into
the third argument of every local form. The forms vanish on the
erased players and give~\eqref{eq:recombine} by trilinearity.
\end{proof}

\section{The colored graph}\label{sec:graph}

We give details of the expansion estimate to fix all constants.
The base graph is a variant of the torus expanders of Margulis~\cite{Margulis}
and Gabber and Galil~\cite{GG}. We use the Fourier argument with shears of
coefficient three. See Lee~\cite{Lee} for related constructions.

\begin{proof}[Proof of Lemma~\ref{lem:graph}]
Write $N=L^2$ and let the base vertices be $(\mathbb Z/L\mathbb Z)^2$.
From every point draw an undirected edge to its image under each of
\[
 (x,y)\mapsto(x+1,y),\quad (x,y+1),\quad (x+3y,y),\quad (x,y+3x).
\]
Keep multiplicities and count a loop twice toward the degree.
This gives a connected multigraph of degree eight.

\paragraph{Balanced cuts.}
We claim that a set of density $\rho\in[1/8,7/8]$ has at least
$10^{-6}N$ crossing edges. Suppose otherwise. Subtract the mean from
its indicator and divide by $\sqrt{\rho(1-\rho)}$ to obtain $f$ of
unit norm for the uniform probability measure. For each of the four
permutations $\pi$ and its inverse,
\[
                \|f-f\circ\pi\|_2^2
                   <\frac{10^{-6}}{\rho(1-\rho)}<10^{-4}.
\]
Indeed the numerator before normalization is the fraction of points
whose image is on the other side of the cut.

Use the orthonormal characters
$\exp(2\pi\mathrm i(ax+by)/L)$, with orthogonality given by
geometric summation. Let $\mu(a,b)=|\widehat f(a,b)|^2$.
This is a probability measure with no mass at $(0,0)$. Use centered
representatives of frequencies and let
$C=\{(a,b):|a|,|b|\le L/10\}$.
Outside the first coordinate interval the phase change under the
first translation has magnitude at least $2\sin(\pi/10)>1/2$.
Thus the mass there is below $4\cdot10^{-4}$, and the same holds
for the second interval. Hence $\mu(C)>0.999$.

The frequency shears are $(a,b)\mapsto(a,b\pm3a)$ and
$(a,b)\mapsto(a\pm3b,b)$. For each such permutation $\tau$,
$|\mu(\tau S)-\mu(S)|<0.02$ for every set $S$. Indeed the difference
of the squared norms on $S$ is bounded by the norm of the difference
of the two Fourier vectors times the sum of their norms, which is
less than $0.01\cdot2$.

Partition the nonzero frequencies into $A=\{|a|\ge |b|\}$ and its
complement $A'$. The two vertical shears send $A\cap C$ into disjoint
parts of $A'$. There is no wraparound since $|b\pm3a|\le0.4L$,
and the sign of $(b\pm3a)/a$ distinguishes the images. Likewise the
horizontal shears send $A'\cap C$ into disjoint parts of $A$.
It follows that
\[
 \mu(A')\ge2\mu(A\cap C)-0.04,\qquad
 \mu(A)\ge2\mu(A'\cap C)-0.04 .
\]
Adding gives $1\ge2\mu(C)-0.08>1$, a contradiction.

\paragraph{Replacement by blocks.}
Use a block of $64$ black vertices $B_{ij}$ and $64$ white vertices
$W_{ij}$ for each base vertex, with both indices modulo eight. In a
block join $B_{ij}$ to
\[
              W_{ij},\qquad W_{i+1,j},\qquad W_{i,j+1}
\]
in colors $XY,XZ,YZ$, respectively. Assign the eight edges
$B_{ii}W_{ii}$ bijectively to the eight base incidences, say in
permutation order, with outgoing before incoming. For each base
edge exchange the white endpoints of the two assigned edges.
The three colors remain perfect matchings of size $64N$. A swapped
edge between blocks cannot duplicate either unit step. For a loop
its endpoints have distinct diagonal indices, so again there is no
duplication.

The last two colors form cycles of length 16. Before the exchanges
each cycle using the first color also has length 16 and contains
exactly one assigned edge, since one index is fixed on the cycle.
Each exchange joins two distinct such cycles into one of length 32,
even for a base loop. Blocks stay internally connected after all
assigned edges are removed. Indeed the last two colors connect all
black vertices of a fixed index sum. The unassigned first-color
edges link each such sum to the preceding one, since at most two
of the eight pairs with a given sum are diagonal. Connectivity of
the base graph now gives connectivity of the whole graph.

\paragraph{Cuts after replacement.}
A cut of size $r<t$ splits at most $r$ blocks, by internal
connectivity. If both sides contain at least a quarter of the
vertices, the base set of blocks wholly on the first side has density
between $1/4-r/N$ and $3/4$. Its boundary has size at most $r+8r$.
Indeed every base edge between opposite intact blocks gives a
crossing, and there are at most $8r$ incidences at split blocks.
This contradicts $9r<10^{-6}N$ and the balanced-cut estimate.
\end{proof}

\section{Conclusion and Open Questions}
The construction separates ordinary linear sharing from strong
multiplication by an exponential factor, even per element of an
arbitrarily long secret. The proof uses the bilinear
form of each player's contribution.

How much of the separation survives if each player may apply an arbitrary function
to its two shares before an additive reconstruction? Can one obtain
a comparable separation with a substantially larger explicit
constant in the exponent?

\appendix
\clearpage
\section{Formal coverage}\label{app:lean}
\raggedright
The following Lean 4.36.0 results in the namespace
\texttt{Strong23} give Theorem~\ref{thm:main} with its stated constants
and the consequence for polynomial conversions. Put $C_0=6B^{64}$.

\texttt{Family.explicitSeparation} constructs the family for
$L^2\ge40000000$ and $q+1=2^{160}$. The proposition \texttt{Separates} includes a
monotone formula and a linear sharing of size at most $C_0 n$,
the $Q_3$ property, between $2^{\lfloor n/D_0\rfloor}$ and $2^n$ maximal corrupt sets, the lower bound $\ell\,2^{\lfloor n/D_0\rfloor}$ and
the replication upper bound. \texttt{exponentialSeparation} gives
unbounded $n$. For arbitrary $C,k$ and any player threshold,
\texttt{noPolynomialConversion} gives a policy beyond that threshold
with an input span program of size $s_0$ over any finite field.
For every output field and finite nonempty set of secret coordinates, total
length exceeds $C(s_0+1)^k\ell$. This last step uses mathlib's
\texttt{tendsto\_pow\_const\_div\_const\_pow\_of\_one\_lt}.

\paragraph{Construction.}
\texttt{Expand.basePoincare} bounds $|S|(N-|S|)$ by $21N$ times
the base boundary, using the unnormalized Fourier transform,
\texttt{ZMod.isPrimitive\_stdAddChar}, \texttt{AddChar.sum\_eq\_zero\_of\_ne\_one}
and \texttt{ZMod.valMinAbs\_spec}. \texttt{Expand.cuts} uses one
representative black vertex per block. \texttt{Expand.partitions}
certifies closed blocks of at most 16 black vertices for each pair
of colors. This suffices for the formula without computing exact
cycle lengths. \texttt{Matching.q3}, \texttt{Family.maximalCount}
and \texttt{Family.playerCount} check the policy and exact counts.
The edges of each color are indexed by their black endpoint.
This fixes the pairing in Section~\ref{sec:witness}.
\texttt{Matching.Partitions.correct} and \texttt{Matching.Partitions.sizeBound} check the four-level formula, counting player occurrences. \texttt{Formula.ordinary}
constructs a linear dealer for one field element and linear recovery. \texttt{Ordinary.privateLaw}
couples uniform coins by a permutation and \texttt{Ordinary.spanIff}
proves the span criterion with one row per coordinate.
\texttt{Dimensions.spanSize} bounds the columns by
$7+6(h+1)B^{64}$ and ensures that every player labels a row.

\paragraph{Lower and upper bounds.}
\texttt{Separates.lower} allows any field with a probability mass
function for each secret. \texttt{Private.agree} derives support
matching from equality of the marginals on every corrupt set.
\texttt{Matching.lower} uses \texttt{Products}, which gives one
family of local matrices for each corrupt set, zero there and valid
for every pair of secrets and every pair of shares in their supports. The rank proof
uses \texttt{primeCopy}, \texttt{packedBound} and
\texttt{globalProjection}, with mathlib's
\texttt{AddChar.primitiveZModChar}, \texttt{Matrix.rank\_mul\_le\_left},
\texttt{Matrix.rank\_le\_card\_width}, \texttt{Matrix.rank\_one}
and \texttt{Fintype.prod\_sum}. \texttt{Graph.Cuts.covarianceAll}
gives~\eqref{eq:shift} using a potential that is zero on more
than three quarters of the vertices. The unit shift suffices for
\texttt{Phase.violation} and \texttt{Shift.remove}, which cancel
all complete orbits below the cutoff. \texttt{profile},
\texttt{countBound} and \texttt{rate} give the integer estimates.
\texttt{Family.finiteLower} gives $s\ge\ell\,2^{38t-122}$.
\texttt{averageAndMaximum} gives the per-player consequences.
\texttt{Separates.coordinatewise} and \texttt{Separates.triple}
check the two reductions. \texttt{replicated} checks reconstruction,
privacy and recombination for the upper bound.

\paragraph{Scope.}
The axiom reports for \texttt{Family.finiteLower},
\texttt{averageAndMaximum}, \texttt{exponentialSeparation} and
\texttt{noPolynomialConversion} list only \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}.
The minimum instance size observation, the remarks on other
bilinear forms and the literature comparisons are outside the
formalization.
\end{document}